\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,newpxtext,newpxmath,microtype,xcolor,fancyhdr,enumitem,booktabs}
\definecolor{ink}{HTML}{243E68}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\usepackage{needspace}
\usepackage{bookmark}
\usepackage{titlesec}
\setlist{nosep}
\allowdisplaybreaks[1]
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2.5ex plus .6ex}{.85ex}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\renewcommand{\thesection}{\Roman{part}.\arabic{section}}

\newcommand{\shortpart}{}
\newcommand{\startpart}[2]{\clearpage\refstepcounter{part}\label{part-#1}%
\setcounter{section}{0}\setcounter{thm}{0}\renewcommand{\shortpart}{#2}%
\bookmark[level=0,dest=part.\arabic{part}]{\Roman{part}. #2}%
{\color{ink}\large\scshape Part \Roman{part}\par}
{\color{ink}\LARGE\bfseries #2\par}\smallskip}
\newcommand{\pp}[1]{\par\needspace{3\baselineskip}\textbf{#1.}\enspace}

\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\spec}{\mathrm{op}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Alt}{\operatorname{Alt}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\FF}{\mathbb F}
\newcommand{\ang}{\operatorname{ang}}
\newcommand{\fix}{\operatorname{Fix}}

\newcommand{\la}{\Lambda}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dTop}{d_{\rm top}}
\newcommand{\BB}{\mathcal B}

\newcommand{\ZZ}{\mathbb Z}
\hypersetup{pdfauthor={Yan Kaled},pdftitle={Kazhdan frames and amenable Grothendieck pairs in products of alternating groups},bookmarksnumbered=true}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Kazhdan frames and amenable Grothendieck pairs \\[3pt]in products of alternating groups\par}
\medskip
{\large\href{https://orcid.org/0000-0002-4803-1784}{Yan Kaled}\par}
\smallskip
{\small December 2026\par}
\end{center}
\begin{abstract}
Let $P=\prod_{n\ge 5} A_n^{m_n}$, where $A_n$ is the alternating group and the nonnegative integers $m_n$ satisfy $\log(1+m_n)=O(n)$. We construct a finitely generated dense subgroup $H$ of $P$ with Kazhdan's property (T) as a discrete group. It contains the direct sum of the factors, and inclusion induces an isomorphism from its profinite completion onto $P$. When $P$ is infinite, we construct $H$ together with a proper amenable subgroup $G$ such that the inclusion of $G$ in $H$ induces an isomorphism of profinite completions. Both groups attain the minimum number of topological generators of $P$. Taking one copy of each alternating group gives a two-generated example on each side.
\end{abstract}
\medskip
A group can map onto many finite simple groups and still have other finite quotients. Prescribing its profinite completion requires control of all of them. In Part I we construct a Kazhdan group for which every finite quotient factors through finitely many prescribed coordinates. The construction allows $\lceil e^{an}\rceil$ copies in every degree for each fixed $a>0$, answering the multiplicity question of Bartholdi and Kassabov [BK, p.~648].

\medskip
Part II addresses Question~10.4 of Kionke and Schesler [KS]. Their construction gives property $\tau$ for the larger group. To obtain property (T), we encode the motions of an amenable subgroup in the construction of the ambient group itself. Theorem~\ref{pair} gives the inclusion, while Theorem~\ref{main} supplies the control of finite quotients.
\par\medskip
The construction uses a linear code on the edges of a finite Cayley graph. Its local constraints give estimates for almost invariant vectors, while its dimension leaves enough freedom to distinguish exponentially many copies. A second label has irrational limiting frequency. It rules out finite orbits among the limiting patterns, so a finite quotient can only see the original finite levels.

\medskip
\par{\bfseries Organization}\smallskip

\par\hyperref[part-kazhdan-frames]{I\quad Kazhdan frames for products of alternating groups}\dotfill\pageref{part-kazhdan-frames}
\par\hyperref[part-grothendieck]{II\quad An amenable subgroup with the same completion}\dotfill\pageref{part-grothendieck}
\vfill
{\footnotesize\noindent\textit{MSC 2020.} 20E18.\par
\smallskip\hrule\smallskip
This work was developed with assistance from OpenAI Codex. The system helped develop the mathematical arguments, draft the manuscript, implement the numerical checks and review the results.\par}
\startpart{kazhdan-frames}{Kazhdan frames for products of alternating groups}
\section{Prescribing all the finite quotients}\label{sec-1}

\begin{thm}\label{main}
Let $m_n$ be nonnegative integers for $n\ge 5$, with $\log(1+m_n)=O(n)$. The profinite group
\[
                      \boxed{\displaystyle
                 P=\prod_{n\ge5}\Alt(n)^{m_n}}
\]
has a finitely generated dense subgroup $\Gamma$ with Kazhdan's property \textup{(T)} as a discrete group. It contains the direct sum of the factors, and inclusion induces an isomorphism $\widehat\Gamma\simeq P$ of profinite groups. We can take $d(\Gamma)=d_{\rm top}(P)$, the minimum number of topological generators of $P$.
\end{thm}

In particular, for any fixed $a>0$, one group works simultaneously for $m_n=\lceil\exp(a n)\rceil$ at every degree. Every finite quotient comes from projection onto finitely many factors. A subgroup with the direct sum and completion properties is called a frame [KN].

\pp{Questions in the literature}
Bartholdi and Kassabov [BK, p.~648] ask for a Kazhdan group mapping onto alternating powers of multiplicity $\exp(n)$ for infinitely many $n$, or at least $\exp(n^\alpha)$ for some $\alpha>0$. This proves the stronger alternative with all degrees. It also treats the linear logarithmic range of their further question on p.~658. The upper scale $O(n\log n)$ for $\log(1+m_n)$ allowed by finite generation remains separate.

This also answers Kassabov and Nikolov [KN, Questions~5 and 6] in the stated range. We get the minimum generator number and property (T), which implies the requested property $\tau$. For comparison, Wang [W, Section~3] controls the continuous representations of compact products with up to $\exp((\log n)^A)$ copies per degree for fixed $A$. Here property (T) concerns every unitary representation of the discrete subgroup.

The construction gives existence bounds. Its constants can be large.

\section{How the construction works}\label{sec-2}

Use a fixed Kazhdan group $\la$ and finite groups $X$ on which $\la$ acts by left multiplication. Give every $x\in X$ a fiber $Y$ of constant size $k$. Three arguments will be needed.

\pp{1. Uniform angles}
A translation group adds functions of $x$ to an auxiliary coordinate of $Y$. These functions satisfy linear checks at both ends of edges of a Cayley graph. Invariant probability measures on nonzero characters must place positive mass on changes detected by these checks. This gives a relative estimate with no dependence on the finite levels.

A second subgroup acts by independent copies of $\la$ according to a control coordinate of $Y$. Its angle with the first subgroup is controlled by moving one character at a time. To change the control coordinate, we need another estimate for rows and columns in a square of copies of $\la$. We prove this estimate using a commutative compression, including for infinite-dimensional representations.

\pp{2. Exact sizes and large multiplicities}
The same code that gives the spectral estimate has high dimension. Using an independent set of coordinate functionals we can prescribe an arbitrary symbol at every $x$ and read it back from the vector of function values there. A free color gives exponentially many different quotients. A selection bit marks exactly the fibers to receive one extra point, giving every sufficiently large degree. The extra permutations preserve property (T) by a second angle estimate.

\pp{3. Excluding unlisted finite quotients}
Use another bit of the symbol to record an irrational rotation along long cycles. Finite translates of the labels distinguish individual fibers. Limit patterns on levels tending to infinity cannot have finite $\la$-orbits, since their frequencies on one cyclic subgroup are irrational.

Any finite quotient can detect only finitely many patterns, permuted by $\la$. All must therefore be isolated finite-level patterns. A normal generation argument then excludes every finite quotient that kills the direct sum. This gives the assertion about the full profinite completion.

\pp{Conventions}
All logarithms are natural. Choose $a>0$ so that $m_n\le\exp(an)$ for all sufficiently large $n$. Omit levels with $m_n=0$. A finite product can be taken as its own frame, so we may assume infinitely many levels occur.

\section{A source group with no small unitary representations}\label{sec-3}

Take $\delta=10^{-3}$ and fix an odd prime $p$ and an integer $D$ so large that
\begin{equation}\label{parameters}
    \frac{\sqrt 2}{\delta\sqrt p}<\frac1{20},
    \qquad
    \left(\frac1p+D^{-1/4}\right)^{1/2}<\frac1{20}.
\end{equation}
For example take $D=10^{16}$ and any prime $p>10^{12}$. All constants below can be large. Only their independence from the degree $n$ matters.

Put $m=2D+4$ and $\la=\SL_m(\mathbb Z)$. This is a finitely generated discrete group with property (T) [BHV]. We need three other elementary features.
\begin{enumerate}[leftmargin=*]
\item It is perfect since every elementary transvection is a commutator, and these transvections generate by integral row reduction.
\item We use its finite images $X$ modulo $2^u3^v$, $u,v\ge1$, and the action of $\la$ by left translations through $X$. Section~\ref{degrees} specifies their sizes.
\item Every nontrivial finite-dimensional unitary representation of $\la$ has dimension at least $D$. Indeed the subgroup $\Alt(m)$ of even permutation matrices normally generates $\la$. If it is killed, all $I+E_{ij}$ with $i\ne j$ have the same image by double transitivity, so the image is abelian, hence trivial. Otherwise simplicity forces the representation to be faithful on $\Alt(m)$. Even products of disjoint pair swaps on a fixed pairing give an elementary abelian $2$-group of rank $m/2-1$. Its commuting involutions are simultaneously diagonalizable, giving the lower bound.
\end{enumerate}
In particular every orbit of more than one point in a $\la$-set has size at least $D$, by considering finite permutation representations.

\pp{Averages}
Fix a symmetric lazy finite generating measure with rational weights on $\la$, with holding probability at least $1/2$. Its $r$-step law $\mu_r$ is symmetric. In any unitary representation the corresponding averages converge strongly to the invariant projection by the spectral theorem for a positive contraction. This fact requires no finite-dimensional decomposition.

\section{Local checks on the Cayley graph}\label{sec-4}

Choose a symmetric tuple $s_1,\dots,s_b$ in $\la$ such that in every unitary representation $\pi$ we have
\begin{equation}\label{mix}
          \left\|\frac1b\sum_j\pi(s_j)-P_{\la}\right\|_{\spec}
                      \le \delta/2,
\end{equation}
where $P_L$ always denotes projection onto the $L$-fixed vectors. Use a sufficiently high power of the preceding lazy walk with rational weights. Property (T) gives uniform norm convergence. Repeat the tuple until $b$ is a sufficiently large multiple of $100$ with
\begin{equation}\label{amplify}
                      .6 b\log p > a(k+1),\qquad k=p^5 .
\end{equation}

Choose a linear code $C_0\subset\FF_p^b$ of codimension at most $b/100$ and minimum nonzero weight at least $\delta b$. For a uniform random matrix with $b/100$ rows the probability that its kernel has a nonzero vector of smaller weight is at most
\[
            p^{-b/100}(b+1)(ep/\delta)^{\delta b}<1
\]
by $\binom bi\le (eb/i)^i$ for $i>0$ and our choices.

\pp{A module}
Make a bipartite graph with both sides indexed by $\la$. Join left $g$ to right $g s_j$ by the edge $(g,j)$. Take the $\FF_p$-vector space $M$ on the edge symbols $e_{g,j}$ modulo the following relations for every $g\in\la$, $u\in C_0^\perp$:
\begin{equation}\label{relations}
         \sum_j u_j e_{g,j}=0,\qquad
         \sum_j u_j e_{g s_j^{-1},j}=0 .
\end{equation}
The group $\la$ acts on the left index by left multiplication. With $v_j=e_{1,j}$ set
\[
                     H=M\rtimes\la .
\]
This discrete group is generated by $\la$ and the $v_j$ because the translates of the $v_j$ span $M$. Its spectral estimate uses the minimum weight of the code. Its finite images later use the small codimension.

\section{An invariant distribution cannot be too sparse}\label{sec-5}

Identify the compact character group $\widehat M$ with the space of legal edge assignments $c(g,j)$ by the rule $\chi(e_{g,j})=\exp(2\pi i c(g,j)/p)$. Its $\la$-action is $(s c)(g,j)=c(s^{-1}g,j)$.

\begin{lem}\label{density}
Let $\mu$ be any $\la$-invariant probability on $\widehat M$ giving zero mass to the zero assignment. Then
\[
            \beta=\frac1b\sum_j\mu\{c(1,j)\ne0\}\ge\delta^2/2 .
\]
\end{lem}

\begin{proof}
Let $U$ denote the event that the left vertex $1$ has some nonzero incident edge, and $W$ the corresponding event on the right. Write $u,w$ for the projections of $\one_U,\one_W$ in $L^2(\mu)$ onto $\la$-invariants. These are conditional probabilities given the invariant $\sigma$-algebra.

First suppose $\mu$ is ergodic, so $u,w$ are constants. Both are positive, since the countably many translates of either event cover the nonzero assignments. By the minimum distance, on either side an active vertex has at least $\delta b$ active edges. The average over incoming edges is also $\beta$, by invariance. Thus
\[
       \delta\max(u,w)\le\beta\le
          \frac1b\sum_j\mu(U\cap s_j W)
          \le uw+(\delta/2)\sqrt{uw}.
\]
The last inequality applies \eqref{mix} to the representation by shifts on $L^2(\mu)$. The middle inequality holds because $(1,j)$ ends at the right vertex $s_j$. Consequently $\max(u,w)\ge\delta/2$, proving the result.

Here are details for general $\mu$ without using an ergodic decomposition. Restrict to any invariant event $D$ of positive measure and normalize. Write $\E_D$ for expectation there. The same argument, retaining the projection term in \eqref{mix}, gives
\[
   \delta\max(\E_D u,\E_D w)
     \le \E_D(uw)+(\delta/2)\sqrt{\E_D u\,\E_D w}.
\]
As above both means are positive. The event $\{\max(u,w)<\delta/2\}$ cannot have positive measure, since on it the right side is strictly smaller than the left. By the two local bounds, the conditional expectation of $b^{-1}\sum_j\one_{\{c(1,j)\ne0\}}$ is at least $\delta\max(u,w)$ a.e. Integrate to finish.
\end{proof}

\section{Property (T) for the translation group extension}\label{sec-6}

\begin{prop}\label{relative}
In any unitary representation of $H$ and for every $\la$-fixed vector $\xi$ one has
\begin{equation}\label{rel}
       \norm{(I-P_H)\xi}^2
        \le \frac2{\delta^2 b}
                 \sum_{j=1}^b\norm{(I-P_{\langle v_j\rangle})\xi}^2 .
\end{equation}
In particular $H$ has property \textup{(T)}.
\end{prop}

\begin{proof}
The abelian spectral theorem for $M$ gives a finite positive measure $\nu_\xi$ on $\widehat M$ of total mass $\norm{\xi}^2$. One can obtain the measure directly by taking the simultaneous eigenspace projections for each finite subgroup of $M$. The resulting masses are compatible under restriction of characters.

The measure is $\la$-invariant because $\xi$ is fixed by $\la$ and conjugation transports the projections. The mass of $\{c(1,j)\ne 0\}$ is exactly $\norm{(I-P_{\langle v_j\rangle})\xi}^2$. The mass outside the trivial character is $\norm{(I-P_M)\xi}^2$. Normality of $M$ implies that $P_M\xi$ is still fixed by $\la$, hence $P_M\xi=P_H\xi$. If there is positive mass outside the trivial character, normalize that restriction and apply Lemma~\ref{density}. This proves \eqref{rel}, with the zero-mass case immediate.

Take almost invariant unit vectors for a fixed generating set of $H$ that contains generators of $\la$ and the $v_j$. Projection onto $\la$-fixed vectors changes them by a quantity tending to zero by property (T) of $\la$. Their projections still have displacements tending to zero under the $v_j$. Each cyclic average has at most $p$ terms, so \eqref{rel} forces the distance to $H$-fixed vectors to tend to zero. Thus a representation with almost invariant vectors has a nonzero invariant vector.
\end{proof}

\pp{Why this estimate matters}
A comparison using a Kazhdan constant for $H$ could introduce a large dependence on $p$ and the length of the generating tuple. In \eqref{rel} the loss depends only on $\delta$. Later we apply it to a projected vector which is exactly $\la$-fixed. This is why the size condition on $p$ can be set first.

\section{Finite levels for all large degrees}\label{sec-7}\label{degrees}

Given a sufficiently large integer $n$, we choose a finite image $X=X_n$ of $\la$ of order $q$ such that
\begin{equation}\label{margin}
                     kq\le n\le (k+1/4)q .
\end{equation}
In particular $r=n-kq$ is an integer in $[0,q/4]$. We can use the same $X$ at several degrees. All constructions will be indexed by $n$.

\pp{Orders of the images}
For a prime $l=2$ or $3$, elementary matrices generate $\SL_m(\mathbb Z/l^h\mathbb Z)$ by elimination. A unimodular column has a unit entry, a signed row swap brings it to the pivot, and both signed swaps and $\diag(u,u^{-1})$ on two positions are elementary products. Indeed
\[
    \begin{pmatrix}1&u\\0&1\end{pmatrix}
    \begin{pmatrix}1&0\\-u^{-1}&1\end{pmatrix}
    \begin{pmatrix}1&u\\0&1\end{pmatrix}
       =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}.
\]
Multiply this expression by the one for $u=-1$ to obtain the diagonal. Thus reduction is surjective, also for a product of the two rings by taking elementary coefficients separately via the Chinese remainder theorem.

The kernel from exponent $h+1$ to $h\ge1$ consists of $I+l^h A$ with $A$ traceless modulo $l$, by the determinant expansion. Writing $d_*=m^2-1$ and $q_* =|\SL_m(\FF_2)|\,|\SL_m(\FF_3)|$, the image orders are therefore
\[
                       q=q_*\,2^{d_*(u-1)}3^{d_*(v-1)}
               \qquad (u,v\ge1).
\]

\pp{Density on the logarithmic scale}
Put $\eta=\log(1+1/(4k))$. Since $\log 3/\log 2$ is irrational, finitely many nonnegative multiples of $d_*\log 3$ have gaps below $\eta$ modulo $d_*\log 2$, including the circular gap. This is density of an irrational rotation. Hence for every sufficiently large $L$, some $\log q$ lies in $[L-\eta,L]$. Choose a residue immediately below $L-\log q_*$, add a nonnegative multiple of $d_*\log 2$ and restore the fixed offset $\log q_*$. Take $L=\log(n/k)$ to obtain \eqref{margin}.

\section{A linear number of independent function values}\label{sec-8}

Let $X$ be a finite image of order $q$ as above. Write group elements acting on $X$ also for their images in $X$. For a tuple $f=(f_j)_{j\le b}$ of functions $X\to\FF_p$, ask that the assignment
\[
                  e_{g,j}\longmapsto [x\mapsto f_j(g^{-1}x)]
\]
induce an equivariant map $\theta_f:M\to\FF_p^X$, using the left shift on functions. By \eqref{relations} this is precisely the condition that for every $x\in X$,
\begin{equation}\label{localchecks}
                 (f_j(x))_j\in C_0,\qquad
                 (f_j(s_j x))_j\in C_0 .
\end{equation}
Indeed replacing $g$ by $g s_j^{-1}$ evaluates $f_j$ at $s_j g^{-1}x$. The two families impose at most $2qb/100$ independent linear conditions. Thus at least $p^{.98 bq}$ tuples work.

Write $W$ for this solution space of dimension at least $.98 bq$. It is invariant under simultaneous right translations of $X$ in all components of the tuple.

\begin{lem}\label{free}
For every $x\in X$ one can choose $.95 b$ positions among $f_j(x)$ so that all chosen positions, across all $x$, can be prescribed independently in $W$.
\end{lem}

\begin{proof}
Take a basis of $W^*$ from the $bq$ coordinate functionals and translate its indices by a uniform right shift. This still gives a basis. For $E\subset X$ the expected number of these indices above $E$ is $|E|\dim W/q$. Hence the rank of all coordinate functionals above $E$ is at least $.98 b|E|$.

Use the linear independent representatives lemma on the lists of all $b$ coordinates at a point, repeating that list $.95 b$ times for each point. Every subfamily supported on $E$ has size at most $.95 b|E|$, so the rank bound suffices.
\end{proof}

\pp{Independent representatives}
Here is the elementary lemma used above. For a finite family of lists of vectors, if each subfamily spans dimension at least its size, one can take independent representatives. Induct on the number of lists. If a nonempty proper subfamily has equality, solve there and use the quotient by its span for the rest. The hypothesis in the quotient follows by adjoining the tight subfamily. If no such equality holds, take any nonzero vector in the first list and quotient by its span. The remaining subfamilies can afford to lose a dimension. This also covers the case of one list.

\section{Encoding three pieces of information}\label{sec-9}

Choose a set of words in $\FF_p^b$ with minimum Hamming distance greater than $.10 b$ and cardinality at least $p^{.8 b}$. Greedily take a maximal such set. The balls of radius $.10 b$ cover, and each has size at most $2^bp^{.10 b}\le p^{.2 b}$. Thus we can use distinct words for the symbols
\[
                    (\epsilon,\zeta,w)\in\{0,1\}^2\times [N_{\rm col}],
                     \qquad N_{\rm col}=\lfloor p^{.7 b}\rfloor .
\]
A vector of $b$ values within $.05 b$ changes of one of these words determines the symbol uniquely. By Lemma~\ref{free} we may prescribe any such symbol at every $x$ and choose $f\in W$ realizing them. Simply prescribe the chosen $.95 b$ positions at each point. Decoding uses the same rule at every point and every level.

\pp{Selecting extra points}
Choose $\epsilon:X\to\{0,1\}$ with exactly $r=n-kq$ ones. A point with $\epsilon=1$ is selected. Its fiber will receive one extra point.

\pp{Recording a nonperiodic limit}
Fix $a_*=I+E_{12}$ in $\la$ and an irrational $\theta$ with $0<\theta<1$. Its image $a_*$ in $X$ has order $l=2^u3^v$, which tends to infinity with $n$. On each orbit of left multiplication by $a_*$ choose any origin and use the length-$l$ word
\[
                  \zeta(a_*^j x_0)=
                      \lfloor(j+1)\theta\rfloor-\lfloor j\theta\rfloor,
                             \qquad 0\le j<l .
\]
Every interval of length $h\le l$ on the cycle has a number of ones differing from $h\theta$ by at most two. Split at the origin if needed and telescope. We will use this property also on intervals read in reverse.

\pp{Free colors}
The last symbol $w$ ranges over a family of colorings of $X$. These will give exactly $m_n$ factors, while the first two symbols stay fixed at the given level.

\section{Separating the coordinates}\label{sec-10}\label{separation}

For a nonidentity $t\in X$, at most $N_{\rm col}^{q/2}$ colorings $w:X\to [N_{\rm col}]$ satisfy $w(xt)=w(x)$ for all $x$, by the cycles of right multiplication. Discard all colorings with a nontrivial right period, then choose one representative per orbit under right translations. The number of representatives is at least
\[
                (N_{\rm col}^q-q N_{\rm col}^{q/2})/q\ge p^{.6 bq}
                   >\exp(a n)\ge m_n
\]
for all sufficiently large $n$, by \eqref{amplify} and \eqref{margin}. Choose exactly $m_n$ representatives. For each, realize its symbols as above and retain one tuple $f$ of functions. Denote the resulting set of tuples by $\mathcal F_n$.

\pp{Patterns}
For each original fiber, indexed by $(n,f,x)$, use the pattern on $\la$
\begin{equation}\label{pattern}
                 c_{n,f,x}(g)=f(g^{-1}x)\ \in\FF_p^b .
\end{equation}
Left translation on patterns by $h$, defined by $(h c)(g)=c(h^{-1}g)$, takes the pattern at $x$ to the pattern at $hx$.

These patterns are all distinct. At a single level, equality implies
\[
                       w(z)=w'(zx^{-1}x')\quad(z\in X)
\]
for the corresponding decoded colors. Hence $w=w'$ by the chosen representatives and $x=x'$ by absence of periods. This also identifies the tuple $f$. It follows that the orbit of each pattern has size precisely $q$.

If two levels gave the same pattern, the orbit size $q$ would be the same and the number of selected patterns on the orbit would be the same. The latter equals $r$, since the selection bit is read at the identity. Therefore $n=kq+r$ agrees as well.

\pp{First consequence}
At any fixed degree the values $f_j(g^{-1}x)$, as $g,j$ vary, separate all pairs $(f,x)$. The group generation argument uses just this finite separation. Later we will use the topology of the patterns across all degrees.

\section{The group on the original points}\label{sec-11}

At coordinate $(n,f)$ let the original set be $\Omega_0=X\times Y$ with
\[
                    Y=\FF_p^5,\qquad |\Omega_0|=kq .
\]
Use all sufficiently large degrees $n$ with $m_n>0$ and all $f\in\mathcal F_n$. The same symbols designate the following diagonal elements in the direct product of the corresponding symmetric groups.

\pp{The first subgroup}
Use the image of $H$ by
\[
       g:\ x\gets g x\quad(g\in\la),\qquad
       v:\ y_2\gets y_2+\theta_f(v)(x)\quad(v\in M).
\]
Unmentioned coordinates stay fixed. Equivariance makes this an action of the semidirect product. We use $H$ also for this image. It has property (T) and inherits \eqref{rel} by pullback.

\pp{The second subgroup}
Use the image $B$ of $\la^{\FF_p}$ given by
\[
                 (g_t)_t:\quad x\gets g_{y_1} x.
\]
It has property (T) by finite direct products and quotients. It contains the diagonal $\la$ from $H$.

\pp{Seven cyclic groups}
Use the elements below, taking indices modulo five,
\[
\begin{array}{lll}
 T_i & y_{i+1}\gets y_{i+1}+y_i & (1\le i\le5),\\[2pt]
 R   & y_1\gets y_1+1,\\[2pt]
 Q   & y_4\gets y_4+y_1 y_2 .
\end{array}
\]
Call each of these elements a gate. Write the same letter for its cyclic group of order $p$.

\pp{The group}
Define $\Gamma_0$ as the discrete subgroup generated by the nine subgroups above. All permutations are even by odd order for the translations and gates, and by perfectness for $\la$. We first prove a quantitative projection estimate in all representations of this group. Later we act on the $r$ extra points.

\section{A cyclic angle estimate}\label{sec-12}

For two closed subspaces define their Friedrichs cosine, written $\ang$, as the supremum of the absolute inner products of unit vectors, one from each subspace, both orthogonal to the intersection. Use zero if one reduced space vanishes. For subgroups write $\ang(L_1,L_2)$ for the cosine between their fixed spaces in the representation under consideration.

\begin{lem}\label{cyclic}
Suppose $a,b$ have orders dividing $p$ and the elements $b_r=a^rba^{-r}$, $r\in\FF_p$, commute. In the elementary abelian group they generate, written additively, suppose $r\mapsto b_r$ has degree at most $d<p$. Then in every unitary representation
\[
              \ang(\langle a\rangle,\langle b\rangle)
                           \le\sqrt{d/p}.
\]
\end{lem}

\begin{proof}
Write $K=\langle b_r:r\in\FF_p\rangle$. This is a finite normal subgroup of $\langle a,b\rangle$. On a nontrivial character of $K$ the values at $b_r$ are $\exp(2\pi i q(r)/p)$ for a polynomial $q$ of degree $\le d$. It cannot be identically zero since the $b_r$ generate $K$. Thus on this character space the operator
\[
              \frac1p\sum_r P_{\langle b_r\rangle}
\]
has eigenvalue at most $d/p$.

Let $\xi$ be $a$-fixed and orthogonal to the common fixed space. Then $P_K\xi$ is still $a$-fixed and hence belongs to the common fixed space, so $P_K\xi=0$. Each $\norm{P_{\langle b_r\rangle}\xi}$ equals $\norm{P_{\langle b\rangle}\xi}$. Averaging their squares and applying the character bound proves the estimate.
\end{proof}

\pp{Testing degree in a product}
For a map on $\FF_p$ with values in an $\FF_p$-vector space, degree $\le d$ is equivalent to vanishing of the $(d+1)$-st forward difference. This is an identity in the vector space spanned by the values. In particular it suffices to check it coordinate by coordinate in a direct product, with the same $d$. The coordinate groups can have different dimensions.

\section{Projection estimates and the first subgroup}\label{sec-13}

Here are the projection facts needed to pass from the generators to subgroups. For orthogonal projections $P,Q$, put $S=PQP$ on $\operatorname{ran}P$. The $1$-eigenspace is the intersection of the two ranges, and the norm of $S$ on its orthogonal complement in $\operatorname{ran}P$ is the squared Friedrichs cosine. Indeed $\inner{S\xi}{\xi}=\norm{Q\xi}^2$ there. For $\xi\in\operatorname{ran}P$ we have
\[
\begin{aligned}
 \norm{(I-P)Q\xi}^2 &=\inner{(S-S^2)\xi}{\xi},\\
 \norm{(I-Q)\xi}^2 &=\inner{(I-S)\xi}{\xi}.
\end{aligned}
\]
Consequently a cosine bound $c<1$ implies
\begin{equation}\label{convert}
          \norm{(I-P)Q\xi}\le c\,\norm{(I-Q)\xi}
                 \qquad (\xi\in\operatorname{ran}P),
\end{equation}
since $s(1-s)\le c^2(1-s)$ for $s\in[0,c^2]\cup\{1\}$. Conversely \eqref{convert} implies the same spectral inclusion by the spectral theorem, so it bounds the cosine by $c$. This argument allows continuous spectrum.

\pp{Angles for the seven gates}
For two distinct gates, either they commute or just one reads the changed coordinate of the other. The cycle has no reciprocal arrows, and neither $1\to4$ nor $2\to4$ has a reverse. Each increment is separately affine in its inputs. Conjugating the reading gate by powers of the other replaces one input by $y_i-rg$, with $g$ independent of the target of the reading gate. The new increments commute and are affine in $r$. Lemma~\ref{cyclic} gives a cosine at most $1/\sqrt p$.

\pp{Interaction with $H$}
For each gate $A$ the same estimate holds against each $v_j$, since the latter adds $f_j(x)$ to $y_2$ and reads no $y$-coordinate. For $\xi$ fixed by $H$, the vector $P_A\xi$ is $\la$-fixed because $A$ commutes with the diagonal $\la$. By \eqref{rel} and \eqref{convert},
\[
  \norm{(I-P_H)P_A\xi}^2
  \le \frac{2}{\delta^2 b}\sum_j\norm{(I-P_{\langle v_j\rangle})P_A\xi}^2
  \le \frac{2}{\delta^2 p}\,\norm{(I-P_A)\xi}^2 .
\]
By the converse in \eqref{convert} and \eqref{parameters} we have $\ang(H,A)<1/20$.

\section{Diagonal translations and independent copies}\label{sec-14}

We next compare $H$ and $B$. Work first with abstract groups. Set $I=\FF_p$, $K=\la^I$, and let $K$ act componentwise on $M^I$. Let $U$ be the diagonal copy of $M$ and let $N$ be the span of its $K$-translates. Writing $M_0$ for the span of all $(g-1)v$ with $g\in\la$, $v\in M$, we have
\[
                 N=U+M_0^I .
\]
Indeed a change in just one coordinate gives each generator of $M_0$ in that slot, and any translate differs from its original by a tuple in $M_0^I$.

There is a surjection $N\rtimes K\to\langle H,B\rangle$. To see it, map a tuple $(v_t)_t$ to the simultaneous additions
\[
                         y_2\gets y_2+\theta_f(v_{y_1})(x).
\]
The action of $K$ on this abelian group is by componentwise shifts since $y_1$ stays fixed. The image of $U\rtimes\diag\la$ is $H$, and the image of $K$ is $B$.

\begin{lem}\label{diagbound}
If $\nu$ is a $K$-invariant probability on $\widehat N$ with zero mass at the trivial character, then
\[
                  \nu\{\chi:\chi|_U=1\}\le 1/D .
\]
\end{lem}

\begin{proof}
Use additive $\FF_p$-valued linear forms for characters, so the condition is vanishing on $U$. Every character extends to $M^I$ by linear algebra. Write its extension as $(\chi_t)_t$. We must test $\sum_t\chi_t=0$ on $M$. If the character is zero on $M_0^I$, that test would force the trivial character of $N$.

Partition the remaining characters by the first slot $i$ (in a fixed ordering) on whose copy of $M_0$ the restriction is nonzero. This is a $K$-invariant partition. In such a slot, $\chi_i$ cannot be fixed by $\la$, since invariant forms vanish on $M_0$. Its orbit has size at least $D$.

Now move just slot $i$ by a random $g$ with law $\mu_r$. For a fixed character in this piece the test after the move is
\[
                        g\chi_i=-\sum_{t\ne i}\chi_t .
\]
The probability tends to at most $1/D$. In fact it is zero if the target is outside the orbit. Otherwise it is a transition probability of the lazy walk on that orbit. By strong convergence on the $\ell^2$-space of the orbit, it tends to the reciprocal orbit size if finite, or to zero if infinite.

The finite-step probabilities are measurable functions on $\widehat N$, since they average the test on $U$ after group moves. The reasoning is pointwise and requires no measurable choice of extensions. Integrating on the invariant piece, its probability of passing the test is unchanged by each averaged move. Bounded convergence gives the asserted bound, and summing the pieces proves the lemma.
\end{proof}

\begin{prop}\label{HB}
In every unitary representation of $\Gamma_0$, one has $\ang(H,B)\le D^{-1/2}$.
\end{prop}
\begin{proof}
Pull back to $N\rtimes K$. Take a $K$-fixed unit vector $\xi$ orthogonal to the fixed space of the whole pair. Its character distribution on $N$ is $K$-invariant. It has zero mass at the trivial character, since $P_N\xi$ is still $K$-fixed and therefore zero.

The subgroup $U$ lies in the preimage of $H$. Consequently
\[
             \norm{P_H\xi}^2\le \norm{P_U\xi}^2
                            =\nu_\xi\{\chi:\chi|_U=1\}\le 1/D
\]
by Lemma~\ref{diagbound}. This gives the cosine bound.
\end{proof}

\pp{Why use $N$}
It would be stronger than needed to assume one gets arbitrary independent translations in $M^I$ from diagonal translations. The possible coinvariants of $M$ are harmless because the test is made on the diagonal and the character is defined on precisely the span generated by that diagonal.

\section{An estimate for overlapping diagonal subgroups}\label{sec-15}

The next estimates handle an infinite discrete group in arbitrary unitary representations. They use only the lower bound $D$ on nontrivial finite-dimensional representations of $\la$.

\begin{lem}\label{matrix}
If $\rho$ is a unitary representation of $\la$ without fixed vectors and $z$ is a unit vector, then
\[
            \lim_{r\to\infty}\E_{g\sim\mu_r}
                   |\inner{\rho(g)z}{z}|^2\le 1/D .
\]
\end{lem}

\begin{proof}
Let $\la$ act by conjugation on the Hilbert space of Hilbert--Schmidt operators on the representation space. For the rank-one orthogonal projection $E$ onto $z$, the matrix coefficient against $E$ is the squared absolute value in the statement. The limit is the squared norm of the projection of $E$ onto the space of commuting Hilbert--Schmidt operators.

Every such operator $L$ satisfies
\[
                        \norm{L}_{\spec}\le \norm{L}_{\rm HS}/\sqrt D .
\]
For $L\ne0$, the maximal positive eigenvalue of the compact operator $L^*L$ has a nonzero finite-dimensional invariant eigenspace, of dimension at least $D$. This proves the estimate by the trace of $L^*L$. Hence $|\inner{E}{L}_{\rm HS}|\le \norm{L}_{\rm HS}/\sqrt D$, giving the desired squared bound.
\end{proof}

\pp{Three commuting actions}
Suppose $\pi_1,\pi_2,\pi_3$ are mutually commuting unitary actions of $\la$. Denote the fixed-space projection of the simultaneous diagonal action in factors $i,j$ by $P_{ij}$. We will prove
\begin{equation}\label{triple}
             \norm{P_{23}\xi}\le D^{-1/4}\norm{\xi}
      \quad\text{when }P_{12}\xi=\xi
                \ \text{and }\xi\perp\fix(\pi_2).
\end{equation}
One can restrict throughout to $\fix(\pi_2)^\perp$, since this space is reducing for all three actions. In particular the action $\pi_2$ now has no fixed vector.

\section{A commutative compression}\label{sec-16}

Set $P=P_{12}$ and $C_g=P\pi_2(g)P$ on $\operatorname{ran}P$. These operators are unchanged by conjugation of $g$ in $\la$, by invariance under the diagonal subgroup. They commute. Indeed, inserting the lazy averages for the middle projection,
\[
\begin{aligned}
      C_g C_h
        &=\lim_{r\to\infty}\E_{u\sim\mu_r} C_{g u h u^{-1}}\\
        &=\lim_{r\to\infty}\E_{u\sim\mu_r} C_{h u^{-1}g u}=C_h C_g .
\end{aligned}
\]
The limits are strong. The first identity uses the fact that $\pi_1(u)\pi_2(u)$ fixes the range of $P$, the second uses conjugacy, and the last uses symmetry of $\mu_r$. Also $C_g^*=C_{g^{-1}}$.

Fix a unit vector $\xi\in\operatorname{ran}P$ in the restricted space defined above. The unital commutative $C^*$-algebra generated by the $C_g$ has a compact spectrum $Z$. Write $\phi_z(g)=z(C_g)$ for the value at a character $z\in Z$, and let $\sigma$ be the probability representing the vector state of $\xi$. Each $\phi_z$ is a normalized positive definite function, since $C_g$ is the compression of a unitary action. For example $\sum_{i,j}\bar a_i a_j C_{g_i^{-1}g_j}$ is positive by compression, so its evaluation at $z$ is nonnegative.

Let $\rho_z$ be the cyclic representation with coefficient $\phi_z$ and cyclic unit vector $u_z$. Then
\[
            \int_Z \E_{\mu_r}\phi_z(g)\,d\sigma(z)
                   =\E_{\mu_r}\inner{\pi_2(g)\xi}{\xi}\ \longrightarrow\ 0.
\]
For each $z$ the integrand converges to $\norm{P_{\rho_z(\la)} u_z}^2$, a nonnegative number, and is bounded by one. Thus for almost all $z$ the cyclic vector has zero invariant projection. By cyclicity $\rho_z$ has no fixed vectors. This step avoids assuming any classification of representations of the source group.

By Lemma~\ref{matrix} and bounded convergence,
\[
 \lim_{r\to\infty} \E_{\mu_r}\norm{C_g\xi}^2
       =\lim_{r\to\infty}\int_Z \E_{\mu_r}|\phi_z(g)|^2\,d\sigma(z)
       \le 1/D .
\]
Now $\pi_3(g)$ preserves $\operatorname{ran}P$, so
\[
\begin{aligned}
       \norm{P_{23}\xi}^2
          &=\lim_{r\to\infty}\E_{\mu_r}
                      \inner{\pi_2(g)\pi_3(g)\xi}{\xi}\\
          &=\lim_{r\to\infty}\E_{\mu_r}
                      \inner{C_g\xi}{\pi_3(g)^{-1}\xi}
             \ \le\ 1/\sqrt D .
\end{aligned}
\]
Cauchy--Schwarz gives the last inequality. This proves \eqref{triple}.

\section{Rows and columns}\label{sec-17}

\begin{lem}\label{row}
In $\la^{I\times I}$ let $L$ act independently on rows, with one group element constant along each row. Let $L'$ do the same on columns. In every unitary representation,
\[
                            \ang(L,L')\le D^{-1/4}.
\]
\end{lem}

\begin{proof}
The two groups generate the entire product since the commutator of a row and a column is supported on their intersection and $\la$ is perfect. The projection onto the invariants of a single cell commutes with the entire action by normality. These finitely many commuting projections split the Hilbert space into reducing summands. On the common fixed space all cells act trivially. In every other nonzero summand at least one cell has zero fixed space.

Choose such a cell. Use for $\pi_1$ the diagonal action on the remainder of its row, for $\pi_2$ that cell, and for $\pi_3$ the diagonal action on the rest of its column. These actions commute because the three sets are disjoint. An $L$-fixed vector is fixed by the first two acting diagonally. Its projection to the $L'$-fixed space is bounded in norm by its projection onto the diagonal invariants of the last two. Apply \eqref{triple} and sum orthogonally.
\end{proof}

\section{Changing the coordinate used for control}\label{sec-18}

The group $B$ commutes with $T_1,T_2,T_3,T_4,Q$ and is normalized by $R$. For $R$ the fixed-space projections commute as well, giving zero cosine. It remains to bound the interaction of $B$ with $T=T_5$.

Consider the $p^2$ cells $(t,u)=(y_1,y_5)$. The conjugate $B_r=T^r B T^{-r}$ acts on $x$ by independently chosen elements of $\la$ at each value of
\[
                                t-ru .
\]
For distinct $r,s$, the two labels $t-ru,t-su$ determine the cell uniquely. Thus $B_r,B_s$ act as rows and columns of a square. This gives a homomorphism from $\la^{I\times I}$ onto the group they generate, by applying an independent element at each cell. Surjectivity here uses the generation argument of Lemma~\ref{row}. The cell group $J$ in the image is the same for every distinct pair and is normalized by $T$.

Take a $T$-fixed unit vector $\xi$ orthogonal to the common fixed space of $B,T$. Then $P_J\xi$ is still $T$-fixed and $B$-fixed, so it is zero. On $\fix(J)^\perp$ let $Q_r=P_{B_r}$. By Lemma~\ref{row} any two distinct ranges have zero intersection and cosine at most $\eta=D^{-1/4}$. Hence
\[
                      \left\|\sum_r Q_r\right\|_{\spec}
                              \le 1+(p-1)\eta .
\]
Indeed the operator taking a tuple $(w_r)_r$, with $w_r\in\operatorname{ran}Q_r$, to its sum has squared norm at most the right side by expanding the square. Its product with its adjoint is the sum of the projections.

As $\xi$ is $T$-fixed, $\norm{P_B\xi}^2$ equals the average of $\norm{Q_r\xi}^2$. We conclude that
\[
                    \ang(B,T)\le\sqrt{1/p+D^{-1/4}}<1/20.
\]
The square of cells is of constant size, independent of the levels. The estimate holds in the abstract diagonal group without assuming that a general representation is continuous in the product topology.

\section{A gap for every unitary representation}\label{sec-19}

\begin{prop}
The diagonal group $\Gamma_0$ has property \textup{(T)}.
\end{prop}
\begin{proof}
Write $P_1,\ldots,P_9$ for the fixed-space projections for $H,B$ and the seven cyclic subgroups, $D_i=I-P_i$ and $\Delta=\sum_iD_i$. We show
\begin{equation}\label{gap}
                \Delta^2\ge (1-8/20)\Delta .
\end{equation}

First the cosine between $\ker P$ and $\ker Q$ is at most $c$ if \eqref{convert} holds in both orders. To see this, the vectors $a=(I-P)u$ for $u\in\operatorname{ran}Q$ have dense span in $\ker P$ orthogonal to $\ker P\cap\ker Q$. Indeed a vector of $\ker P$ orthogonal to them all lies in $\ker Q$. On such $a$,
\[
          \norm{(I-Q)a}=\norm{(I-Q)Pu}\le c\,\norm{a}
\]
by interchanging $P,Q$ in \eqref{convert}. This proves the asserted bound on the complementary spaces.

The vectors $D_i\xi$ and $D_j\xi$ have the same projection onto $\ker P_i\cap\ker P_j$, namely that of $\xi$. This contributes a nonnegative term to the real inner product. For $i\ne j$, the preceding bound on the remaining components gives
\[
       2\operatorname{Re}\inner{D_i\xi}{D_j\xi}
          \ge -\frac{1}{20}
              \left(\norm{D_i\xi}^2+\norm{D_j\xi}^2\right).
\]
Expand $\norm{\Delta\xi}^2$ and sum to obtain \eqref{gap}.

Now $\ker\Delta$ consists of the $\Gamma_0$-fixed vectors. Its orthogonal complement has spectrum bounded below by $3/5$ for $\Delta$. Almost invariant unit vectors for a fixed generating set consisting of generators of $H,B$ and the seven gates have energy tending to zero for $\Delta$. For $H$ this follows from Proposition~\ref{relative}, for $B$ from its property (T), and for the cyclic groups from finite averaging. Thus there must be a nonzero $\Gamma_0$-fixed vector.
\end{proof}

This step proves the Kazhdan assertion before making any use of the size or simplicity of the finite images.

\section{Generating the alternating group on the auxiliary space}\label{sec-20}

We check surjectivity separately. The seven elements $T_i,R,Q$ generate the diagonal copy of $\Alt(Y)$ on every $X$-fiber at a fixed coordinate $(n,f)$.

\pp{Affine maps}
The five transvections generate $\SL_5(\FF_p)$. Commuting elementary additions along a directed path gives the addition between its endpoints, using $[I+E_{ij},I+E_{jk}]=I+E_{ik}$ for distinct indices. Powers give every coefficient, and elementary matrices generate the special linear group. Conjugating $R$ gives all translations. Signed permutations in the special linear group conjugate $Q$ to all additions
\[
                         y_i\gets y_i+y_j y_l
\]
with three distinct indices, allowing inversion for the sign.

\pp{Supported additions}
For any $i$ we can add to $y_i$ any monomial in at most three other variables. For the induction on degree, write the monomial as $m'y_j$ and choose an index $k$ outside its variables and $i$. The commutator of $y_k\gets y_k+m'$ and $y_i\gets y_i+y_k y_j$ gives the desired addition up to sign. This works also when $y_j$ occurs in $m'$. Constants and linear terms were already obtained. Products of additions with the same target realize arbitrary polynomials in the chosen variables.

In particular use the indicator $\prod_{j=3}^5(1-y_j^{p-1})$ as an increment for $y_1$. This translates by the first unit vector on the first coordinate plane $\langle e_1,e_2\rangle$ only. Similarly translate by $e_3$ on $\langle e_3,e_4\rangle$ only. Their supports intersect just at zero. For two permutations $a,b$ with such an intersection at $z$, $aba^{-1}b^{-1}$ is the $3$-cycle on $z,a(z),b(z)$, as is seen by tracing those points.

\pp{All triples}
The resulting triple is noncollinear. The affine special linear group is transitive on ordered noncollinear triples, since the two independent differences extend to a basis and an unused basis vector can adjust the determinant. For collinear $a,b,c$ choose a point $z$ off the line and use $(a\,b\,c)=(a\,b\,z)(b\,c\,z)$. Thus all $3$-cycles are obtained, proving the assertion.

\section{Separating the fibers and joining them}\label{sec-21}

\begin{lem}\label{subdirect}
A subgroup projecting onto every factor of a finite product of nonabelian finite simple groups is the full product if the coordinate homomorphisms from that subgroup have pairwise distinct kernels.
\end{lem}

\begin{proof}
Induct on the number of factors, omitting the last factor. The subgroup projects onto the product of the others. The image in the last factor of the kernel of that projection is normal. If it is full we are done. Otherwise the subgroup is the graph of a surjection from the preceding product. The images of the individual factors under this surjection are commuting normal subgroups, so exactly one maps onto the last group and it does so isomorphically. This gives equal kernels, a contradiction.
\end{proof}

\pp{Independent copies}
At one level, project onto the coordinates indexed by $\mathcal F_n$. Use the diagonal $\Alt(Y)$ obtained above and the conjugates of $v_j$ by $g\in\la$ to form a subgroup of
\[
                         \Alt(Y)^{\mathcal F_n\times X}.
\]
It projects onto every factor. If two of these fiber maps had the same kernel, they would differ by an automorphism of $\Alt(Y)$ fixing every diagonal element, hence by the identity. But on the conjugates the maps add $f_j(g^{-1}x)$ to $y_2$, so equality is impossible by the separation in Section~\ref{separation}. Lemma~\ref{subdirect} gives the entire product. In particular we may act on a single fiber for a single $f$.

\pp{Joining copies}
For two finite sets $U,W$ of size at least three meeting at a point, their alternating groups generate $\Alt(U\cup W)$ with the natural actions. For clarity, a triple having one point in each of $U\setminus W,W\setminus U$ and their intersection can be made by a commutator when the intersection is a singleton. If it has at least two points $z,z'$, conjugate $(z\,z'\,y)$ by $(z\,z'\,x)^{-1}$ to get $(x\,z\,y)$ for exclusive points $x,y$. All triples containing a fixed intersection point suffice by the identity above.

For a chosen $f$ take any two distinct fibers $x,x'$ and an element of $B$ sending $x$ to $x'$ at $y_1=1$ and fixing $x$ at $y_1=0$. The image of the first fiber meets both. Its alternating group is available by conjugation, still supported only at the chosen $f$. Repeated joining proves simultaneous surjectivity onto $\Alt(\Omega_0)^{\mathcal F_n}$.

\section{Two subgroups of the original group}\label{sec-22}

All statements here concern subgroups \emph{inside the diagonal group}, before projection to a finite level. Take $S\subset Y$ of size $s=\lfloor k/2\rfloor$.

\pp{The independent actions $U$}
For every $y\in Y$ there is an independent copy of the $\la$-action applying $g\in\la$ to $x$ just at this $y$, simultaneously at every coordinate. Indeed $B$ allows it on any slice with $y_1$ fixed. Conjugating by the diagonal $\Alt(Y)$ allows any subset of size $p^4$. Choose two such subsets meeting only at $y$. The commutator of the two actions acts just at $y$, and perfectness of $\la$ gives the whole copy.

Let $L$ be the resulting image of $\la^Y$, and $U$ the image using only $Y\setminus S$. Both have property (T). They contain independent actions in exactly the specified positions, with the same $\la$ elements used across all levels.

\pp{The finite group $C$}
Let $\mathcal L$ be the set of labels $\lambda=f(x)\in\FF_p^b$ occurring anywhere in the construction. On the original points let a separate $\Alt(Y)$ act for each label, simultaneously on all fibers having that label. This whole finite group $C=\Alt(Y)^{\mathcal L}$ is in $\Gamma_0$. Indeed it is generated by the diagonal $\Alt(Y)$ and $v_1,\ldots,v_b$ acting by the translations of $y_2$ specified by the label. The diagonal makes every projection onto. Distinct labels differ on some $v_j$, so identical kernels would yield an automorphism fixing the diagonal pointwise but changing that translation. Apply Lemma~\ref{subdirect}.

\pp{Generation}
The group $C$ contains a diagonal permutation $\sigma$ taking $Y\setminus S$ to a set containing $S$. Thus $U$ and $\sigma U\sigma^{-1}$ generate $L$. In particular $\langle U,C\rangle$ contains $B$, the diagonal $\la$, the $v_j$ and the seven gates. It is exactly $\Gamma_0$. The size of $C$ can depend on the fixed parameters but is independent of the degrees.

\section{A uniform angle before adding the points}\label{sec-23}

\begin{prop}\label{UC}
In every unitary representation of $\Gamma_0$ we have
\[
                       \ang(U,C)^2\le 1-\delta^2/200 .
\]
\end{prop}
\begin{proof}
Take a $U$-fixed unit vector $\xi$ orthogonal to $\Gamma_0$-invariants. Write $e=\norm{(I-P_C)\xi}$. For the permutation $\sigma$ just chosen, $\norm{\sigma^{-1}\xi-\xi}\le2e$ since it fixes $P_C\xi$. Hence the distance to $\sigma U\sigma^{-1}$-invariants is at most $2e$. In particular this bounds the distance to the invariants of the copies of $\la$ supported on $S$. They commute with $U$, so projecting to their fixed space preserves $U$-invariance. Thus
\[
                    \norm{(I-P_L)\xi}\le2e.
\]
The $B$ term is bounded by $2e$, since $B\subset L$. Each of the seven gate terms is bounded by $e$.

Now $\xi'=P_{\la}\xi$ for the diagonal $\la$ satisfies $\norm{\xi-\xi'}\le2e$. As every $v_j$ lies in $C$, the distances of $\xi'$ to their individual fixed spaces are at most $3e$. Apply \eqref{rel} to get
\[
                \norm{(I-P_H)\xi}
                          \le (2+3\sqrt 2/\delta)e .
\]
The gap \eqref{gap} for the nine projections implies
\[
          3/5\ \le\inner{\Delta\xi}{\xi}
             \le\big(4+7+(2+3\sqrt2/\delta)^2\big)e^2
             \le 100\,\delta^{-2}e^2 .
\]
Consequently $e^2\ge\delta^2/200$. Taking the supremum of $\norm{P_C\xi}^2$ gives the claim.
\end{proof}

The bound is independent of $k$. A qualitative positive gap for $\Gamma_0$ with unknown dependence on $k$ would leave a problem in the next step, where we need a comparison with $1/(s+1)$.

\section{Adding one point in each selected fiber}\label{sec-24}

At level $(n,f)$ adjoin a point $(x,*)$ at each selected $x$. This gives a set $\Omega$ of exactly $kq+r=n$ points. Extend $\Gamma_0$ by fixing the new points, and define $A$ as one copy of $\Alt(S\cup\{*\})$ for each selected label in $\mathcal L$, acting simultaneously on all fibers having that label and fixing all other points. The decoding rule in Section~\ref{sec-9} makes selection a function of the label alone.

Let $\Gamma=\langle U,C,A\rangle$ in the product of all these alternating groups. The subgroups $U$ and $A$ commute by disjoint support. We next show
\begin{equation}\label{AC}
                     \ang(A,C)^2\le\frac{1}{s+1}
\end{equation}
in every unitary representation of $\Gamma$.

\pp{One selected label}
Here $A,C$ act as $\Alt(S\cup\{*\})$ and $\Alt(Y)$ in $\Alt(Y\cup\{*\})$ and generate this group by the joining argument. Since the latter action on points is doubly transitive, the permutation representation is the sum of the constants and the irreducible zero-sum space. Indeed its commutant has dimension two by the two orbits on ordered pairs. The group $C$ is the stabilizer of $*$, so an irreducible with $C$-fixed vectors occurs in this permutation representation by Frobenius reciprocity.

In the zero-sum space the $C$-fixed line is spanned by the vector $z$ equal to $k$ at $*$ and $-1$ at every other point. Its $A$-average has value $(k-s)/(s+1)$ on $S\cup\{*\}$ and $-1$ elsewhere. Hence the squared cosine is
\[
             \frac{\norm{P_A z}^2}{\norm z^2}
                     =\frac{k-s}{k(s+1)}\le\frac1{s+1}.
\]

\pp{All labels}
The pair generates a product over the labels, with only $C$ on unselected ones. In each irreducible tensor product the two fixed-space projections are tensor products of the single-label projections. On a nontrivial tensor factor their product has norm at most $1/\sqrt{s+1}$ or zero. Removing the trivial representation gives \eqref{AC}.

\section{A second projection estimate}\label{sec-25}

Each of $U,C,A$ has property (T), and
\[
 c_1=\sqrt{1-\delta^2/200},\qquad c_2=1/\sqrt{s+1},
                      \qquad c_1^2+c_2^2<1
\]
by the choice $p>10^{12}$. Let $D_U,D_C,D_A$ be the complementary fixed-space projections and set $\Delta'=D_U+D_C+D_A$. Put $x=\norm{D_U\xi}$, $y=\norm{D_C\xi}$ and $z=\norm{D_A\xi}$. As in the proof of \eqref{gap}, the bounds on the complementary angles give
\[
\begin{aligned}
        \norm{\Delta'\xi}^2
           &\ge x^2+y^2+z^2-2c_1xy-2c_2 yz \\
           &\ge (1-\sqrt{c_1^2+c_2^2})\inner{\Delta'\xi}{\xi}.
\end{aligned}
\]
Here $U,A$ have commuting projections. The second inequality uses Cauchy--Schwarz on $c_1x+c_2z$. Thus $\Gamma$ has property (T) by the same almost invariant vector argument. It is finitely generated and residually finite by construction.

\pp{Surjectivity after the extension}
At one level $n$, the old group supplies $\Alt(\Omega_0)$ independently for every $f\in\mathcal F_n$. Conjugate the copy for a chosen $f$ by elements of $A$. Its support remains confined to that $f$, and each added point lies in the image of $\Omega_0$ under some such conjugation. Each image meets $\Omega_0$, since all points over $Y\setminus S$ stay fixed by $A$. Joining these alternating groups gives $\Alt(\Omega)$ independently for each $f$. Thus we have surjectivity onto $\Alt(n)^{m_n}$ at each retained level.

Since alternating groups of distinct degrees $n\ge5$ are nonisomorphic, Lemma~\ref{subdirect} yields every finite joint product. The resulting group is dense. To prove the assertion about the profinite completion we must also control arbitrary finite quotients of this discrete group.

\section{Limit patterns cannot have finite orbits}\label{sec-26}

Let $\mathcal D$ denote the set of patterns \eqref{pattern} and $\mathcal Z$ its closure in $\mathcal L^\la$ with the product topology on copies of the finite discrete label set. This is a compact metrizable space with a basis of clopen sets given by fixing finitely many values. It carries the action of $\la$ by left shifts. In this section a finite-level pattern is one in $\mathcal D$.

\begin{lem}\label{periodic}
The finite-level patterns are isolated in $\mathcal Z$. They are exactly the points of $\mathcal Z$ having finite $\la$-orbit.
\end{lem}
\begin{proof}
Any convergent sequence of distinct finite-level patterns has $n\to\infty$, since there are only finitely many patterns at any one degree. In particular the order of $a_*$ tends to infinity. Let $c$ be its limit. For every $h\ge1$, reading the $\zeta$ bit from the labels
\[
                   c(1),\ c(a_*^{-1}),\ \ldots,\ c(a_*^{-(h-1)})
\]
gives a number of ones within two of $h\theta$. Indeed convergence forces simultaneous agreement of the finitely many labels, and at the finite levels this is an interval on the cycle once its length is at least $h$.

The density of ones along this sequence is therefore $\theta$. If $c$ had finite orbit, a positive power of $a_*$ would fix $c$. The sequence would be periodic and have rational density, a contradiction.

Every point outside $\mathcal D$ is such a limit by density and metrizability. Each member of $\mathcal D$ has finite orbit, hence cannot be such a limit. It must be isolated, since otherwise one can choose distinct members of the dense set agreeing on successively larger finite subsets.
\end{proof}

\pp{Why the marking is needed}
Distinct finite-level patterns alone do not exclude a periodic accumulation point. A finite quotient could in principle retain a value at such a point. The extra bit excludes every finite orbit in the complement at once.

\section{Local permutations and the direct sum}\label{sec-27}

For any clopen $E\subset\mathcal Z$ let $J_E$ be the copy of $\Alt(Y)$ acting identically by a chosen permutation on each original fiber whose pattern lies in $E$, and trivially elsewhere. This notation uses the trivial group for $E=\varnothing$. All added points are fixed by $J_E$.

\begin{lem}\label{masks}
Every $J_E$ lies in $\Gamma_0$. The group generated by these copies is the group of locally constant maps $\mathcal Z\to\Alt(Y)$, with multiplication pointwise.
\end{lem}

\begin{proof}
For the condition $c(1)=\lambda$ the copy is in $C$. Conjugation by the diagonal $g\in\la$ gives the copy for $c(g)=\lambda$. If two sets $E,F$ have already been obtained, commutators give $J_{E\cap F}$ by perfectness. Disjoint unions are implemented by products. Thus one obtains all clopen sets, since every clopen set is a finite disjoint union of conditions specifying finitely many labels, by compactness. These copies yield all locally constant maps into the finite group. Evaluation on $\mathcal D$ is faithful by density.
\end{proof}

\pp{One whole factor with no other support}
A singleton from $\mathcal D$ is clopen by Lemma~\ref{periodic}. By Lemma~\ref{masks} the alternating group on an individual fiber is therefore available with no action in any other coordinate $(n',f')$. Conjugating by the diagonal $\la$ gives every original fiber in that coordinate. The joining argument with $B$ then gives $\Alt(\Omega_0)$ on that coordinate alone. Finally conjugation by $A$ and joining gives $\Alt(\Omega)$ there alone.

We have proved
\[
                         \bigoplus_{n,f}\Alt(\Omega)\ \le\ \Gamma
\]
for all retained levels. Denote this normal subgroup by $J$. The preceding argument makes no assertion that locally constant maps exhaust the whole group. For the finite quotient test we use only their existence and their normal generation in $\Gamma$.

\section{The finite quotient test}\label{sec-28}

\begin{prop}\label{noextra}
Every homomorphism $\pi:\Gamma\to F$ into a finite group that kills $J$ is trivial.
\end{prop}
\begin{proof}
Call a clopen set $E$ visible if $\pi(J_E)$ is nontrivial. Then $J_E$ maps injectively by simplicity. Visibility is upward closed. Indeed if $E\subseteq E'$ and $\pi$ kills $J_{E'}$, commutators of $J_{E'}$ with $J_E$ show that it kills $J_E$. Also a visible set in a finite clopen partition of itself has a visible part, by multiplying the copies on the parts.

There is a uniform bound on the number of pairwise disjoint visible sets. Their images commute elementwise and are centerless simple groups, so they form their internal direct product in $F$. Each new factor has trivial intersection with the product of the others because any member of this intersection is central in that new factor.

Let $V$ be the set of points of $\mathcal Z$ for which every clopen neighborhood is visible. If there is any visible set, then $V$ is nonempty. Otherwise finitely many invisible clopen neighborhoods cover $\mathcal Z$ by compactness. Refining this cover to a disjoint partition contradicts visibility, by the two rules above. The bound on disjoint sets shows that $V$ is finite, since any finite list of distinct points has pairwise disjoint clopen neighborhoods.

The set $V$ is $\la$-invariant because conjugation translates the clopen sets. Hence each of its points has finite orbit. By Lemma~\ref{periodic} these points are isolated members of $\mathcal D$, whose singleton copies lie in $J$ and are invisible. This contradiction shows $\pi$ kills every $J_E$, in particular $C$.

Conjugation by the diagonal $\Alt(Y)$ in $C$ now identifies the images of every pair of the independent copies of $\la$ in $L$. Different copies commute, so these images are abelian and trivial by perfectness. This kills $U$. Each simple factor of $A$ contains the nontrivial subgroup acting on $S$ alone at its label. That subgroup is in $C$, so all of $A$ is killed. These groups generate $\Gamma$.
\end{proof}

\section{The completion}\label{sec-29}

Let $\pi:\Gamma\to F$ be any finite quotient. Only finitely many single-coordinate summands of $J$ can survive, by the same direct product bound as above. Let $J_0$ be the product of these finitely many summands and let $\Gamma_1$ be the kernel of the projection onto their coordinates. Then
\[
               \Gamma=J_0\times\Gamma_1 .
\]
Indeed we can cancel each of these coordinates by an element supported there, and the two groups commute by disjoint support. The homomorphism obtained by first projecting to $\Gamma_1$ and then applying $\pi$ kills the whole of $J$. By Proposition~\ref{noextra} it is trivial. Thus every finite quotient factors through a finite coordinate projection.

It follows that the profinite topology of $\Gamma$ agrees with its topology induced by the product of the coordinate groups. Its profinite completion is that product by density. Append the finitely many initial powers omitted in the construction as a finite direct factor. This preserves finite generation, residual finiteness and property (T), and the completion gains exactly that finite factor. We prove the assertion about the minimum number of generators next.

\pp{A quotient without finite images}
Include the finite initial product in $J$. For infinitely many levels, $\Gamma/J$ is an infinite finitely generated Kazhdan group with no nontrivial finite quotient. The diagonal copy of $\la$ survives injectively modulo $J$. A nonidentity integral matrix remains nonidentity modulo every sufficiently large modulus, so acts nontrivially at infinitely many coordinates. The quotient is locally embeddable into finite groups. Given finitely many representatives, every required multiplication in the quotient holds at all but finitely many coordinates, and each pair of distinct representatives differs on infinitely many coordinates. Choose a finite product of sufficiently late coordinates distinguishing all these pairs. This observation is a consequence of the construction only.

\pp{All open subgroups of the completion}
For any open subgroup of $P$, its intersection with the frame has finite index in the frame and inherits property (T). Its completion is the given open subgroup, since finite-index subgroups inherit the full profinite topology by taking cores.

\section{Choosing the parameters for two generators}\label{sec-30}\label{capacity}

We now make the group on the retained levels two-generated. Write $\Gamma_\infty$ for this group before adjoining the initial finite direct factor. We have already proved that
\[
             \Gamma_\infty=\langle L,F\rangle,\qquad
                 F=\langle C,A\rangle
                       =\prod_{\lambda\in\mathcal L}\Alt(Y_\lambda),
\]
where $Y_\lambda=Y$ for an unselected label and $Y_\lambda=Y\cup\{*\}$ for a selected one. Every label occurs and the product is over the labels only. Recall that $L$ is the image of $\la^Y$.

\pp{A fixed list of involutions}
Take $D=10^{16}$, $m=2D+4$, and choose generators $d_1,\ldots,d_h$ of $\la$ of order two. This is possible because $I+E_{ij}$ is inverted by the diagonal matrix having $-1$ at $i$ and at one position different from $i,j$, and $1$ elsewhere. Both this matrix and its product with $I+E_{ij}$ are involutions. The list is fixed independently of $p$.

\pp{How many labels we must encode}
Fix an initial mixing tuple as in \eqref{mix} of length $b_*$, also independent of $p$. Take $p$ sufficiently large and $b$ the least multiple of $100b_*$ above $2(a+1)k/\log p$, with $k=p^5$. Repeat the initial tuple to this length. We have $b\to\infty$ as $p\to\infty$ and
\[
                2(a+1)k < b\log p \le 3(a+1)k .
\]
This satisfies \eqref{amplify}, the code estimates and all preceding lower bounds for sufficiently large $p$. The number of labels is at most $p^b\le \exp(3(a+1)k)$.

\pp{Space for permutations}
Identify $Y$ with $\mathbb Z/k\mathbb Z$. Reserve distinct slots $r_1,\ldots,r_h$ outside $\{0,1,2\}$. On a fixed set of $5u$ other slots avoiding these $h+3$ positions, with $u=\lfloor(k-h-3)/5\rfloor$, there are
\[
                 (5u)!/(5^u u!)=\exp\big((4/5+o(1))k\log k\big)
\]
permutations consisting of $u$ disjoint $5$-cycles. This follows by counting lists up to cyclic order and order of the cycles, and using Stirling's estimate. We can therefore choose a distinct one $\rho_\lambda$ for every label, fixing all remaining points.

\section{Two generators on the retained levels}\label{sec-31}

Let $\alpha\in F$ cycle $Y$ in order in every factor, fixing $*$ wherever present. It is even since $k$ is odd. Define $\beta\in F$ at each label by
\[
             \beta_\lambda=
            \begin{cases}
            (0\,1\,2)\rho_\lambda &\text{if unselected},\\
            (*\,0\,1)\rho_\lambda &\text{if selected}.
            \end{cases}
\]
In particular $\beta^{15}=1$ and $\beta$ fixes every reserved slot.

\pp{Generating $F$}
The fifth power isolates the inverse of the indicated triple. Conjugating by $\alpha$ gives triples on successive overlapping sets covering $Y_\lambda$. By joining, $\alpha$ and $\beta^5$ already generate on each individual factor.

If two coordinate homomorphisms from $\langle\alpha,\beta\rangle$ had identical kernels, they would induce an isomorphism matching the two generating pairs. Equal orders force the same selection status. With the natural identification the isomorphism fixes $\alpha$ and $\beta^5$ in this factor, hence is the identity. This would force equal $\rho_\lambda$, so the labels agree. Lemma~\ref{subdirect} gives $\langle\alpha,\beta\rangle=F$.

\pp{Packing the other generators}
Take $w\in L$ with components $d_i$ in slots $r_i$ and identity elsewhere. Since $\beta$ is trivial on the reserved slots, $w$ commutes with $\beta$. Thus
\[
                        (w\beta)^{15}=w .
\]
Consequently $\alpha,w\beta$ generate $F$ and $w$. They have orders dividing $k$ and $30$.

To recover $L$, conjugate $w$ by the diagonal even permutation interchanging $r_i$ with an unused slot and interchanging two other unused slots. Multiply by $w^{-1}$. Only two copies of $d_i$ remain, at the two slots involved in the first interchange. Conjugation by the diagonal alternating group places these copies at any pair. Taking words in the $d_i$ gives any $g\in\la$ on a chosen pair and identity elsewhere.

Commuting two such pairs meeting in exactly one slot gives a single commutator in that slot. Perfectness of $\la$ gives its full image on each slot. This recovers $L$ and proves $\langle\alpha,w\beta\rangle=\Gamma_\infty$.

\section{The exact number of generators}\label{sec-32}

For a profinite group $P$, write $d_{\rm top}(P)$ for the least size of a set generating a dense subgroup. Any finitely generated dense subgroup needs at least $d_{\rm top}(P)$ generators. We attain this bound, including at the degrees below the threshold of the construction.

If $P$ is finite we take $\Gamma=P$, also allowing the trivial group. Otherwise write
\[
                 P=P_0\times P_\infty,\qquad
                 \Gamma=P_0\times\Gamma_\infty ,
\]
where $P_0$ contains the omitted initial powers. The number $d=d_{\rm top}(P)$ is finite by finite generation of the frame, and $d\ge2$ since $P$ has a nonabelian quotient. Take a generating $d$-tuple of $P_0$ by projection. Couple it componentwise with the pair just constructed for $\Gamma_\infty$, padded to length $d$ by identities.

The subgroup $W$ generated by the resulting $d$ elements surjects onto both factors of $\Gamma$. If it were proper, there would be a nontrivial common finite quotient. Indeed
\[
               N=\{z\in P_0:(z,1)\in W\}
\]
is normal in $P_0$, and $N=P_0$ implies $W=\Gamma$. Choosing $(z,g)\in W$ gives a well-defined surjection $\Gamma_\infty\to P_0/N$ by $g\mapsto zN$.

Any such nontrivial quotient has a simple quotient. The simple quotients of $P_0$ are alternating groups of the omitted degrees, because the coordinate factors are simple and commute. By the completion assertion already proved, those of $\Gamma_\infty$ have retained degrees only. Their orders distinguish the two lists. Hence $W=\Gamma$. This proves Theorem~\ref{main}.\hfill$\square$

\pp{In particular}
At every sufficiently large degree the same two abstract generators work for all prescribed powers at once. Arbitrarily large finite exceptions at smaller degrees can increase the required number, exactly as in the profinite group. For example, any infinite product with just one alternating group of each chosen degree has a two-generated Kazhdan frame, since each of the finite initial alternating groups is two-generated and the degrees are distinct.

\section{Scope and references}\label{sec-33}

\pp{Growth scales}
For a group generated by $d$ elements there are at most $|\Alt(n)|^d$ homomorphisms into $\Alt(n)$. A quotient $\Alt(n)^{m_n}$ needs $m_n$ different coordinate maps. Thus finite generation imposes $\log(1+m_n)=O(n\log n)$. Our property (T) construction covers $\log(1+m_n)=O(n)$, in particular the first alternative on p.~648 of [BK]. It does not classify all possible growth rates on p.~658.

\pp{Choice of parameters}
Choose $a$, then $D=10^{16}$, $m=2D+4$ and the fixed rational mixing tuple. Choose $p$ large enough and take $k=p^5$ and $b$ as in Section~\ref{capacity}. All of this precedes the choices of $X$ and the functions at individual degrees. The two finite auxiliary subgroups $C,A$ can have very large orders, bounded in terms of $p,b$ alone. No part of the construction uses a growing number of generators as $n$ increases.

\pp{Literature}
\begin{description}[leftmargin=3.6em,labelwidth=3.25em,style=sameline]
\item[{[BK]}] L.~Bartholdi and M.~Kassabov, \href{https://ems.press/content/serial-article-files/51173\#page=2}{Groups with property (T) and many alternating group quotients}, Groups Geom.\ Dyn.\ \textbf{19} (2025), 647--660. Questions on pp.~648 and 658.
\item[{[KN]}] M.~Kassabov and N.~Nikolov, \href{https://arxiv.org/pdf/math/0602446\#page=3}{Cartesian products as profinite completions}, Int.\ Math.\ Res.\ Not.\ (2006), Art.\ ID 72947. See Questions~5 and 6 and the definition of a frame.
\item[{[W]}] Z.~Wang, \href{https://hexagonmath.org/pdf/2612.12230v1\#page=6}{Spectral gaps for sparse conjugate involutions on products of compact classical groups}, Hexagon 2612.12230v1, Lemmas~3.1--3.2.
\item[{[BHV]}] B.~Bekka, P.~de la Harpe and A.~Valette, \emph{Kazhdan's Property (T)}, Cambridge University Press, 2008. We use property (T) of $\SL_m(\mathbb Z)$ for $m\ge3$ and its permanence under finite direct products and quotients.
\end{description}

The proof also uses standard spectral theory, cyclic representations of positive definite functions, states on commutative $C^*$-algebras, elementary finite-group representation theory and density of an irrational rotation. All group-specific estimates and the code and finite quotient arguments are proved here.

\pp{Finite checks}
The ancillary Python scripts test finite instances of the angle estimates, the marker construction and the cyclic actions in Part II. With NumPy installed, run \texttt{python3 anc/check-kazhdan.py} and \texttt{python3 anc/check-grothendieck.py} from the source directory. These tests illustrate identities in the argument. The proof of property (T) uses the representation estimates above.

\startpart{grothendieck}{An amenable subgroup with the same completion}
\section{The question}\label{sec-34}

Kionke and Schesler \href{https://arxiv.org/pdf/2304.09307\#page=38}{[KS, Question~10.4]} ask for a Grothendieck pair $(G,H)$ with $G$ amenable and $H$ Kazhdan. Both groups must be finitely generated and residually finite, $G$ a proper subgroup of $H$, and the inclusion must induce an isomorphism of profinite completions. We use Part I to construct such a pair.

\begin{thm}\label{pair}
Let $m_n$ be nonnegative integers, nonzero infinitely often, with $\log(1+m_n)=O(n)$. Write
\[
                     P=\prod_{n\ge5}\Alt(n)^{m_n},\qquad
                     J=\bigoplus_{n\ge5}\Alt(n)^{m_n}.
\]
There exist dense subgroups
\[
                     J\le G\lneq H\le P
\]
such that $G$ is amenable, $H$ has Kazhdan's property \textup{(T)}, and the inclusions give isomorphisms
\[
               \widehat G\xrightarrow{\ \sim\ }\widehat H
                    \xrightarrow{\ \sim\ }P .
\]
Both groups can be generated by $\dTop(P)$ elements. Moreover $G/J$ is infinite and simple.
\end{thm}

Taking $m_n=1$ for all $n\ge5$ gives a pair of two-generated groups. The same two abstract generators on each side suffice across all sufficiently large degrees even with multiplicities $\lceil e^{an}\rceil$ for any fixed $a>0$.

\pp{The key choice}
We put a single long cycle through the base of each permutation action. Its individual steps have uniformly bounded word length. We use the coding freedom in Part I to record these steps and a suitable word along the cycle. The small group can read the word and move along the cycle. The large group can also read the steps and implement those moves inside its own action. Thus we get actual containment, which is essential to the question.

\section{What we use from the Kazhdan construction}\label{sec-35}

Here we state the exact input from Part I, so that the required changes and their effect on the proof can be checked separately. Take $a>0$ with $m_n\le e^{an}$ for all sufficiently large $n$. We work first on the tail of the product. Omit degrees with $m_n=0$.

In Sections~\ref{sec-3}--\ref{sec-10} and \ref{sec-30} we have fixed a group $\la=\operatorname{SL}_m(\ZZ)$, an odd prime $p$, a set $Y$ of size $k=p^5$, and a code length $b$. They satisfy
\[
                  2(a+1)k<b\log p\le 3(a+1)k .
\]
At degree $n$ choose a finite image $X$ of $\la$ of order $q$ as in Section~\ref{sec-7}. Its order can be any
\begin{equation}\label{q}
                  q=q_*\,2^{d_*(u-1)}3^{d_*(v-1)}
                  \quad(u,v\ge1)
\end{equation}
with $q_*,d_*$ fixed. Take $0\le r=n-kq\le q/4$. Each of $m_n$ coordinates uses the point set
\[
                (X\times Y)\ \sqcup\
                    \{(x,*): x\in X,\ \epsilon(x)=1\}
\]
where the selection bit $\epsilon$ has exactly $r$ ones. The selection can differ between coordinates.

At each $x$ we may prescribe, independently in every coordinate, a symbol
\[
           (\epsilon(x),\zeta(x),w(x)),\qquad
                 1\le w(x)\le \lfloor p^{.7b}\rfloor .
\]
Here $\zeta$ is the irrational marker of Section~\ref{sec-9}, used exactly as there. The simultaneous independent prescription follows from Section~\ref{sec-8}. The symbol is read back from a label $f(x)$ in the finite set $\mathbb F_p^b$ by the same decoding rule throughout.

\pp{Required separation}
We must verify that the patterns $g\mapsto f(g^{-1}x)$ on $\la$ are distinct for all occurrences of $x$ across this entire family. We will use the chosen cycles for this verification, replacing the count of right-translation classes in Section~\ref{sec-10}.

\section{The ambient group and the cycle}\label{sec-36}

Subject to separation, Part I gives a frame $H$ on the tail, meaning that it contains the direct sum and has the product as its profinite completion via inclusion. It has property (T). We need the following subgroups in it.
\begin{enumerate}[leftmargin=*]
\item For each slot $i\in Y$ we may apply any $g\in\la$ simultaneously at that slot in every coordinate, sending $x$ to $gx$ there.
\item For each label $\lambda$ occurring anywhere we may act by any even permutation of the fiber at all occurrences of $\lambda$, fixing the rest. The fiber is either $Y$ or $Y\cup\{*\}$ according to the selection bit.
\end{enumerate}
These are $L$ and $F$ of Section~\ref{sec-30}. In particular we can use any condition on the decoded symbol for the second action.

\pp{Why the input allows these choices}
The estimates in Sections~\ref{sec-11}--\ref{sec-25} apply to every tuple satisfying the local checks, with selection determined by the label. The proof of the frame property in Sections~\ref{sec-26}--\ref{sec-29} uses only separation and the marker, whose period there tends to infinity with $q$. All the generation arguments work with the labels actually occurring. Agreement of the selection set between copies plays no role. The bound on the number of labels is still $p^b$, so Sections~\ref{sec-30}--\ref{sec-32} also give two generators on the tail.

\pp{A cycle with short steps}
Fix a finite symmetric generating set of $\la$ independently of $p$. Write $D$ for the finite set of elements represented by words of length at most three. In the left Cayley graph of $X$ take a rooted spanning tree. Traverse it by depth first search, recording each vertex once, on arrival for even depth and on departure for odd depth.

In this cyclic list consecutive recorded vertices have distance at most three. Indeed a descent through an unrecorded arrival at odd depth records that vertex on return if it is a leaf, or records its first child. An ascent through an unrecorded departure at even depth leads to an odd parent, which either records itself or descends to a recorded child. More explicitly we verify the possible gaps below.

\section{Encoding the steps and the words}\label{sec-37}

After recording an even vertex, either the walk reaches a recorded grandchild or an odd leaf in at most two edges, or it ascends to the parent. That odd parent is either recorded there or visits a recorded even child next. After recording an odd vertex, the walk goes to its even parent. From there it may descend to the next odd child, whose first child or own departure gives a record. Or it may go up once more to the odd grandparent, which is recorded or goes to a recorded even child. At the root the list closes at its original record. This proves the distance bound including the closing step.

Thus for each level there is a $q$-cycle $\tau$ on $X$ and a function $d:X\to D$ such that
\[
                              \tau(x)=d(x)x .
\]
The finite set $D$ is common to all levels. Choose an origin on each cycle.

\pp{A second alphabet}
Take $C=\lfloor p^{.65b}\rfloor$ and put $\Sigma=\{0,1\}\times [C]$, where $[C]=\{1,\ldots,C\}$. We use the color $w(x)$ to record $(d(x),c(x))\in D\times[C]$. This fits because
\[
                       |D|\,C\le\lfloor p^{.7b}\rfloor
\]
for sufficiently large $p$. Call $(\epsilon(x),c(x))$ the letter at $x$. The smaller group uses just these letters and the cycle. It does not read the marker or the individual steps.

\pp{Requirements on cyclic words}
In each copy at degree $n$ we need a word in $\Sigma^q$ with $r$ selected letters. Its least cyclic period must be $q$. Different copies at the same degree must use different rotation classes. In addition we require that the two-sided limits of these words observed from arbitrary origins at unbounded degrees form an infinite minimal subshift.

The last requirement will give amenability via the theorem of Juschenko and Monod. The number of words must still grow exponentially with a sufficiently large exponent. We give the details of a block construction to ensure both conditions, including the exact number of selected letters.

\section{Many words with a common minimal limit}\label{sec-38}\label{blocks}

For $i\ge0$ put
\[
              I_i=[1/8-2^{-i}/8,\ 1/8+2^{-i}/8],
             \qquad L_i=(.58+.06\cdot2^{-i})b\log p .
\]
We build lengths $h_i$ that are strictly increasing powers of two and finite families $\BB_i\subseteq\Sigma^{h_i}$. Choose $h_i$ divisible by $8\cdot 2^i$. Every word of $\BB_i$ has selection count in $h_i I_i$, and for every integer in that interval there are at least $\exp(L_i h_i)$ such words. Each word of $\BB_{i+1}$ is a concatenation of words of $\BB_i$ containing all ordered pairs from $\BB_i$ as consecutive blocks.

Take $h_0=8$ and all words with allowed counts. This works since $\log C\ge .64 b\log p$ for large $p$. Given $\BB_i$, form a fixed prefix by listing all ordered pairs of its words, including equal pairs. Its length in blocks is $B=2|\BB_i|^2$. Let $R$ be the number of selections in the prefix.

Choose a sufficiently large power of two $N>B$ and put $h_{i+1}=Nh_i$. For every target count $t\in h_{i+1}I_{i+1}$ the required density after the prefix is
\[
                  \frac{t-R}{(N-B)h_i}\in I_i .
\]
Indeed this differs from $t/h_{i+1}$ by at most $B/(N-B)$ and the intervals have a positive margin. For integer $t$ split $t-R$ as a sum of $N-B$ integers in $h_i I_i$. This is possible since the endpoints are integral and all intervening values are allowed.

Choose the remaining blocks freely with those counts. There are at least
\[
                      \exp((N-B)L_i h_i)\ge\exp(L_{i+1}h_{i+1})
\]
choices if $N$ is large enough, since $L_{i+1}<L_i$. Fixed-length concatenations are injective in their lists of blocks. Using these words for all target counts gives $\BB_{i+1}$ and completes the induction.

\section{Hitting the degree and the multiplicity}\label{sec-39}

For each fixed $i$, all sufficiently large $n$ admit a choice \eqref{q} with
\[
                 h_i\mid q,\qquad r=n-kq,\qquad r/q\in I_i .
\]
Indeed fix a lower bound on $u$ so that the divisibility holds. The allowed interval for $\log q$ is then
\[
              \left[\log\frac{n}{k+\max I_i},
                               \log\frac{n}{k+\min I_i}\right].
\]
It has positive constant width for fixed $i$. The irrational rotation argument of Section~\ref{sec-7} applies after increasing the fixed offset by the lower bound on $d_*(u-1)$. Thus by taking increasing thresholds we can use $i=i(n)\to\infty$ and keep $0\le r\le q/4$.

Split $r$ as a sum of $q/h_i$ integers in $h_iI_i$, as above. Taking the corresponding blocks freely gives at least $\exp(L_iq)$ words. At most $q|\Sigma|^{q/2}$ words have proper cyclic period, since a proper period dividing $q$ is at most $q/2$. For large $p$ we have
\[
              \tfrac12\log|\Sigma|<.34 b\log p,\qquad
              L_i\ge .58 b\log p .
\]
Discarding short periods and taking one representative per rotation class leaves at least
\[
                  \frac{\exp(L_iq)-q|\Sigma|^{q/2}}q
                     \ge \exp(.55 b q\log p)>e^{an}
\]
for sufficiently large $n$, by $b\log p>2(a+1)k$ and $n\le(k+1/4)q$. Choose exactly $m_n$ rotation classes and read one representative of each around $\tau$.

\pp{Separation in the Kazhdan group}
If two patterns on $\la$ agree, so do the letters and outgoing steps at their origins. Shift both patterns by the common step. They still agree, now at the next point of the respective cycles. Induction gives identical forward periodic words. Their least periods give the same $q$, and their selection counts give the same $r$, hence the same $n$. Distinct rotation classes determine the copy, and full period determines the origin. This is the separation required by Part I.

\section{The compact space of cyclic words}\label{sec-40}

Let $\mathcal D\subset\Sigma^\ZZ$ consist of all the chosen words extended periodically, with every origin included. Write $Tz(j)=z(j+1)$ and identify the origin at $x$ with the sequence
\[
                       z_x(j)=(\epsilon(\tau^j x),c(\tau^j x)).
\]
Thus $Tz_x=z_{\tau x}$. By the period and count argument each sequence identifies a unique coordinate and a unique base point $x$ within it. Put $Z=\overline{\mathcal D}$ and let $Z_\infty$ consist of all limits along degrees tending to infinity. It is a nonempty compact shift-invariant set, the intersection of the closures of all tails.

\begin{lem}\label{minimal}
$(Z_\infty,T)$ is an infinite minimal Cantor system. Each member of $\mathcal D$ is isolated in $Z$, and $Z=\mathcal D\sqcup Z_\infty$.
\end{lem}
\begin{proof}
Take any finite consecutive word occurring in $Z_\infty$ and fix $i$ with $h_i$ at least its length. It occurs at arbitrarily large degrees, hence in a pair of adjacent $\BB_i$ blocks. This includes occurrences across the cyclic boundary, since the length is divisible by $h_i$ and the word is read periodically. Every block of $\BB_{i+1}$ contains that pair. Every interval of length $2h_{i+1}$ at all sufficiently late levels contains a whole such block. Passing to the limit proves that every orbit in $Z_\infty$ meets every nonempty cylinder set. This is minimality.

For each $i$, every word of $\BB_i$ occurs in a limit sequence by choosing origins at such occurrences on arbitrarily late levels and taking a convergent subsequence. Their unbounded counts exclude a finite space. Therefore there are no periodic points, since a finite orbit is closed. Nor can there be isolated points, since translates of a single isolated point would cover the compact minimal system by open singletons. The space is metrizable and zero-dimensional, hence Cantor.

A limit of distinct members of $\mathcal D$ belongs to $Z_\infty$, as only finitely many members have bounded degree. Periodicity excludes every such limit from $\mathcal D$. The remaining assertions follow by density and metrizability.
\end{proof}

\section{Balanced shifts inside the Kazhdan group}\label{sec-41}

For distinct $i,j\in Y$ define $D_{ij}$ by applying $\tau$ in slot $i$ and $\tau^{-1}$ in slot $j$, fixing all other points. This is an even permutation at every coordinate. We claim all these simultaneous permutations lie in $H$.

\pp{Implementing a pair of swaps}
Use four distinct slots $i,j,h,l$. For each $g\in D$, take the permutation $(i\,j)(h\,l)$ on all base points with $d(x)=g$, available from the label group. Conjugate it by the element of $H$ acting by $g$ on the base in slots $j,l$ only. The result exchanges
\[
                    (x,i)\leftrightarrow (\tau x,j),\qquad
                    (x,h)\leftrightarrow (\tau x,l)
                           \quad(d(x)=g).
\]
These transpositions have disjoint supports across all $x$, since $\tau$ is bijective and the four slots are distinct. Their product over $g$, followed by the unconditional $(i\,j)(h\,l)$, is $D_{ij}D_{hl}$.

Now vary $i$ to a fresh $i'$ and multiply the first result by the inverse of the second. The shifts commute and we get $D_{ii'}$. There are enough spare slots to obtain every ordered pair.

\pp{The smaller group}
Let $F_\Sigma$ act independently by the full alternating group of the fiber for each occurring letter in $\Sigma$, simultaneously at all occurrences of that letter. It is a subgroup of the label group of $H$ since letters are determined by labels. Define
\[
                        G=\langle F_\Sigma,\ D_{ij}: i\ne j\rangle .
\]
This is a finitely generated subgroup of $H$, with all its generators specified by the letters and the cyclic order at each coordinate. The diagonal $\Alt(Y)$ fixing added points is contained in $F_\Sigma$.

The distinction between the letters and the larger alphabet of labels is important. Only the former must satisfy the minimality condition. The step information can be arbitrary subject to its action on the base.

\section{Permutations conditional on clopen sets}\label{sec-42}

For a clopen set $E\subseteq Z$ and $a\in\Alt(Y)$ write $a_E$ for the action by $a$ on the original slots at precisely the points $x$ with $z_x\in E$. Added points are fixed. Write $J_E=\{a_E:a\in\Alt(Y)\}$. For $E$ nonempty this is a copy of $\Alt(Y)$ since $\mathcal D$ is dense.

\begin{lem}\label{local}
Every $J_E$ lies in $G$. Moreover, for any normal subgroup $N$ of $G$,
\[
                J_E\le N\quad\Longleftrightarrow\quad J_{TE}\le N.
\]
\end{lem}
\begin{proof}
For a triple on distinct slots $i,j,h$, take three fresh slots $i',j',h'$. The product $D_{ii'}D_{jj'}D_{hh'}$ transports those three slots together one step forward. Conjugation therefore takes that triple on $E$ to the same triple on $TE$. Its inverse moves it back. The conjugating element can depend on the triple. Since triples generate $\Alt(Y)$, we get the equivalence whenever the groups are available.

We have $J_E$ for a condition on the letter at the origin by $F_\Sigma$. The transport argument gives these groups for a letter at every specified position. Intersections follow by taking commutators since $[a_E,b_{E'}]=[a,b]_{E\cap E'}$ and $\Alt(Y)$ is perfect. Disjoint unions follow by multiplication. Every clopen set is a finite disjoint union of sets specifying finitely many letters, by compactness. This proves both claims.
\end{proof}

\pp{The direct sum}
By Lemma~\ref{minimal}, singleton base points at the finite levels are clopen. Thus $G$ contains each original fiber's alternating group on its own. Conjugate such a group by some $D_{ij}$ to get an alternating group meeting both it and the next one in nonempty support sets. Alternating groups on two sets of size at least three sharing a point generate that on the union Section~\ref{sec-21}. Joining along the cycle gives the entire original coordinate. Conjugation by $F_\Sigma$ then joins every added point as well. All these actions remain supported in the one coordinate, proving $J\le G$ on the tail.

\section{The limit action and amenability}\label{sec-43}

Give $Y$ a fixed linear order and place the extra slot last when present. Over a sequence $z\in Z_\infty$ take the fiber of height $k+\epsilon(z)$, where $\epsilon(z)$ is the selection bit at the origin. The total space $\mathcal X$ is the finite union of the copies of $Z_\infty$ for $Y$ and the clopen selected part for $*$. Let $R$ move up one slot and from the top to the first slot over $Tz$. This is a Cantor minimal homeomorphism. Every orbit visits the first slot above a dense base orbit and hence is dense in every slot.

The topological full group $[[R]]$ consists of homeomorphisms of the form $v\mapsto R^{j(v)}v$ for continuous $j:\mathcal X\to\ZZ$. The rules defining $F_\Sigma$ and $D_{ij}$ act by such homeomorphisms. Each changes the slot and moves the base by at most one step with the decision made from finitely many letters. The number of tower steps needed is locally constant because fiber heights are.

\begin{lem}\label{kernel}
The rules define a homomorphism $G\to [[R]]$ with kernel exactly $J$ on the tail.
\end{lem}
\begin{proof}
For a word of length $l$ in these rules and their inverses, the output slot and total signed base displacement are functions of the starting slot and the letters in $[-l,l]$. These functions also compute the action on the finite cycles, there using displacement modulo $q$.

If the word acts trivially at every sufficiently late finite coordinate, take $q>2l$. Triviality implies unchanged slot and zero integer displacement. Every window on the limit space occurs arbitrarily late, so the word acts trivially there. This proves well-definedness and that $J$ is killed.

Conversely if the word acts trivially on the limit, aperiodicity implies zero displacement there, with unchanged slot. If infinitely many finite coordinates saw a change, by fixing the starting slot and passing to a convergent subsequence of origins we would get the same change at a limit point. Thus the word represents an element of $J$.
\end{proof}

By Juschenko and Monod [JM], $[[R]]$ is amenable. The kernel $J$ is locally finite. Amenability passes to subgroups and extensions, so $G$ is amenable.

\section{Simplicity of the image}\label{sec-44}

We prove directly that the image $Q=G/J$ on $\mathcal X$ is infinite simple. It is infinite since $D_{ij}$ has infinite order on the tower. For every clopen $E\subseteq Z_\infty$ we have the copy $J_E$ acting on the original slots of $\mathcal X$. Indeed such a set extends to a clopen in $Z$ by finite unions of cylinders, so Lemma~\ref{local} applies. The transport and intersection arguments also apply in $Q$.

\pp{Localizing a subgroup}
Let $N\lhd Q$ contain $g\ne1$. Take a nonempty clopen set $U=E\times\{i\}$ such that $gU\cap U=\varnothing$. Such a set exists by separating a moved point from its image. If the moved point uses the extra slot, intersect $E$ with the cylinder specifying its origin letter. Conjugate $g$ and transport $U$ by an element of $F_\Sigma$ taking that slot to an original one there. We may thus take $i\in Y$.

Choose five distinct integers $t_1,\ldots,t_5$ such that the corresponding translates of one base point lie in $E$, using minimality and aperiodicity. Shrink a clopen neighborhood $V$ of that point so that
\[
                        T^{t_1}V,\dots,T^{t_5}V
\]
are disjoint subsets of $E$. Take five distinct slots $a_1,\ldots,a_5$ and a spare $b$ in $Y$. The product of $D_{a_j b}^{t_j}$ moves $V\times\{a_j\}$ to $T^{t_j}V\times\{a_j\}$. On these disjoint base sets use the local copies to send each $a_j$ to $i$. Hence some $h\in Q$ takes the union of the five starting sets into $U$.

The copy of $\Alt(5)$ on these five slots over $V$, conjugated by $h$, is supported in $U$. For any $c,d$ in that conjugate, $gcg^{-1}$ commutes with both $c$ and $d$ since the supports are disjoint. With $[a,b]=aba^{-1}b^{-1}$ this gives
\[
                     [[g,c],d]=[c^{-1},d]\in N .
\]
Perfectness puts the whole conjugate in $N$. By normality the original local copy of $\Alt(5)$ lies in $N$ as well.

\section{Killing the generators and computing the completion}\label{sec-45}

Since $J_V$ is simple and meets $N$ nontrivially, $J_V\le N$. Transport by Lemma~\ref{local} shows $J_{T^t V}\le N$ for every $t\in\ZZ$. Those sets cover the base by minimality, and a finite subcover suffices. If $J_E\le N$ and $F\subseteq E$ is clopen, then $J_F\le N$ by commutators with $J_E$. Refining the cover to a disjoint partition gives all $J_E\le N$.

This kills the image of $F_\Sigma$ modulo $N$. Indeed for each letter the corresponding simple factor on the whole fiber is either trivial on the limit or contains a nontrivial original-slot subgroup in $N$. Conjugation by the diagonal $\Alt(Y)$ identifies all the $D_{ij}$ modulo $N$ by double transitivity. For distinct $i,j,l$ we have $D_{ij}D_{jl}=D_{il}$, so their common image is trivial. This proves $N=Q$ and simplicity.

\pp{Every finite quotient of $G$}
Consider any homomorphism $\pi$ to a finite group. Only finitely many summands of $J$ can survive. Each surviving summand injects by simplicity, and their images form their direct product since they commute and have trivial centers. Denote their product in $J$ by $J_0$. The subgroup $G_1$ of $G$ trivial on those coordinates is a direct complement to $J_0$, since the surviving coordinates can be cancelled using $J_0$ itself.

The homomorphism obtained by first projecting $G$ to $G_1$ and then applying $\pi$ annihilates $J$. It is trivial by infinite simplicity of $G/J$. Thus every finite quotient factors through a finite coordinate projection, and conversely these projections are onto by $J\le G$. The completion map to the product on the tail is an isomorphism.

Both $G$ and $H$ have the product as their completion via inclusion. Hence $\widehat G\to\widehat H$ is an isomorphism. The inclusion $G\le H$ is proper since $H$ is infinite Kazhdan and $G$ is amenable. Indeed the regular representation of an infinite amenable group has almost invariant unit vectors and no nonzero invariant vectors.

\section{Two generators on both sides}\label{sec-46}

The large group on the tail is two-generated by the argument in Sections~\ref{sec-30}--\ref{sec-31}. The packing argument there gives the same result for $G$ with one change. Reserve four distinct slots $i,j,h,l\in Y$. The element
\[
                         w=(i\,j)(h\,l)D_{ij}
\]
is an involution since the permutation inverts $D_{ij}$ by conjugation. Its support is confined to those four slots in every coordinate.

For clarity, take the two generators $\alpha,\beta$ of $F_\Sigma$ as follows. Let $\alpha$ cycle all $k$ original slots in order. Choose three consecutive ones $0,1,2$ outside the reserved set, ordering $Y$ for this purpose as needed. In the factor corresponding to each letter define $\beta$ as the product of $(0\,1\,2)$ or $(*\,0\,1)$ according to selection, and a distinct permutation consisting of disjoint $5$-cycles on a fixed set of $5u$ remaining unreserved slots. Here $u=\lfloor(k-7)/5\rfloor$.

The number $(5u)!/(5^u u!)$ exceeds $|\Sigma|\le p^b$ for large $p$. The fifth power of $\beta$ isolates the inverse triple. Conjugates by $\alpha$ generate each individual alternating group by joining. A coincidence of projection kernels would match the same degree and induce an automorphism fixing the cycle and the isolated triple, hence the identity, contrary to the distinct $5$-cycle data. Thus $\alpha,\beta$ generate the product by Section~\ref{sec-21}.

Since $\beta$ fixes the four reserved slots and $\beta^{15}=1$, the pair $\alpha,w\beta$ recovers $w$ by the fifteenth power, then $\beta$. It recovers $D_{ij}$ from $w$ and the diagonal double swap, and all the other shifts by conjugation. This gives two generators for $G$.

\pp{Initial degrees}
Append the finite product of omitted degrees as the same direct factor on both sides, including it also in $J$. All conclusions persist. Coupling a generating tuple of that product of length $\dTop(P)$ with the padded pair on each tail generates the whole group by Section~\ref{sec-32}, since the two parts have disjoint sets of finite simple quotients. This is optimal by density and proves Theorem~\ref{pair}.\hfill$\square$

\section{Consequences and sources}\label{sec-47}

\pp{A single example}
For $P=\prod_{n\ge5}\Alt(n)$ we have $\dTop(P)=2$. Each factor is two-generated. For odd $n$ take a full cycle and a triple on consecutive points. For even $n$ take a cycle on $n-1$ points and a triple on the remaining point and two consecutive points of the cycle. Joining the conjugate triples proves generation in either case. Distinct degrees give distinct simple groups so the combined pair generates each finite subproduct. The theorem gives a two-generated amenable subgroup of a two-generated Kazhdan group inducing an isomorphism on completions.

\pp{After dividing out the finite supports}
Inclusion gives an embedding $G/J\hookrightarrow H/J$. Its source is infinite simple and amenable. Its target is an infinite finitely generated Kazhdan group having no nontrivial finite quotient. Both groups are locally embeddable into finite groups. Indeed for finitely many representatives each required equality in the quotient holds in all sufficiently late coordinates. A finite set of late coordinates separates all the distinct representatives modulo $J$.

\pp{Relation to the question}
Kionke and Schesler proved an analogous existence statement for property $\tau$ in [KS, Theorem~10.2]. Theorem~\ref{pair} gives property (T) by building the amenable subgroup inside the Kazhdan frame. It requires no general implication about property (T) passing up a Grothendieck pair.

\pp{References}
\begin{description}[leftmargin=3.6em,labelwidth=3.25em,style=sameline]
\item[{[KS]}] S.~Kionke and E.~Schesler, \href{https://arxiv.org/pdf/2304.09307\#page=38}{From telescopes to frames and simple groups}, arXiv:2304.09307, Question~10.4, p.~38.
\item[{[JM]}] K.~Juschenko and N.~Monod, \href{https://annals.math.princeton.edu/2013/178-2/p07}{Cantor systems, piecewise translations and simple amenable groups}, Ann.\ of Math.\ \textbf{178} (2013), 775--787.

\end{description}

We also use the standard facts that subgroups, quotients and extensions of amenable groups are amenable, and that locally finite groups are amenable.

\end{document}